\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amssymb,mathtools,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P09},pdfsubject={DOI: 10.5281/zenodo.23355634},pdfkeywords={CF Dependence, P09, 10.5281/zenodo.23355634}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\NP}{\operatorname{NP}}

\newcommand{\sgn}{\operatorname{sgn}}
\begin{document}
\title[Deformations of Lucas observations]{Deformations and local arithmetic of Lucas polynomial observations}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355634}{10.5281/zenodo.23355634}.}
\date{13 October 2026}
\begin{abstract}
A common second-order recurrence does not force common factorization behaviour.
We study this distinction for the Lucas source with variable product and for
its level and fixed-product observations. The parameter derivative at an
integer index is controlled by two explicit logarithmic series, which
explain candidate valuation patterns. Using direct integral coefficient
identities and Frobenius reduction (rather than a formal parameter-jet
transfer), we determine the entire negative-slope Newton polygon of
$W_n=(\V_n(2,1+x)-2)/x$ at every odd prime. The last side depends on a
Frobenius-reduced index and cannot in general be read from the first derivative
alone. For the level family $\U_n(2,1+x)-q$ we determine the exact interval of
strict positive interlacing with the neighbouring index $n+2$, including its
endpoint asymptotics. Finally, known periodicity identities for reversed Dickson polynomials,
combined with M\"obius inversion, transfer distinct small-degree
factor counts on the nonsingular locus; the periodicity itself is
not claimed as new. Explicit cyclotomic and
quadratic observations delineate what these geometric and local conclusions
do not imply about rational irreducibility.
The final section gives an exact odd-prime Eisenstein classification
for the zero-companion $W_n$ and stable interlacing chains, which
distinguish arithmetic factorization from real root motion.
\end{abstract}
\maketitle

\section{The question and the mechanism}\label{sec:intro}
The critical polynomials arising in characteristic-function factorization
\cite{P01,P03} and their zero companions \cite{P08} share a Lucas recurrence.
It is tempting to regard this common origin as a reason for their arithmetic
to agree. The useful conclusion is more precise: the source transfers
identities, while factorization depends on which parameter is varied, which
level is selected, and which function of a root is observed.

Our principal example is
\begin{equation}\label{eq:basicfamilies}
 B_n(x)=\U_n(2,1+x),\qquad
 A_{n,q}(x)=B_n(x)-q,\qquad
 W_n(x)=\frac{\V_n(2,1+x)-2}{x}.
\end{equation}
The quotient defining $W_n$ is a polynomial. Throughout, $n$ is an integer
index, $q$ is a level, and $p$ is a prime. The two recurrence parameters are
written $P,Q$; in particular $Q$ is not the level $q$.

There are two different questions. Locally, which sides of a Newton polygon
survive a parameter degeneration? Over the real numbers, for which levels do
two consecutive polynomials of the same parity have strictly interlacing
positive roots? Section~\ref{sec:W} answers the first question for $W_n$ by
a direct proof; Section~\ref{sec:jets} supplies explanatory formal
models, not hypotheses of Theorem~\ref{thm:W}. Section~\ref{sec:levels} answers the second question exactly. The
arithmetic applications then explain why neither answer alone establishes
rational irreducibility.

The local explanation and proof play different roles. Parameter derivatives
and binomial approximation describe the range of a first-jet prediction,
but are not used as proof inputs for Theorem~\ref{thm:W}. That theorem
uses the exact coefficient formulas, Lucas congruences, integrality and
Frobenius reduction to determine all negative sides, including the last one. In the real problem, the difference
$B_{n+2}-B_n$ supplies all boundary contacts; alternating signs prove both
sufficiency and necessity of the resulting interval. These mechanisms avoid
coefficient enumeration as a proof.

\subsection*{Relation to existing results}
Second-order polynomial sequences, their derivatives, resultants and
irreducibility have an extensive literature; see
Fl\'orez--Higuita--Ram\'irez \cite{FHR} and Florez--Saunders \cite{FS}.
We use their recurrence language, not a new definition of Lucas polynomials.
The Taylor and ultrametric principles below are elementary. The specific
content lies in the endpoint-sensitive $W_n$ polygons, the exact level
interval and the use of the known Frobenius identity to locate the
last Newton vertex for the variable-product observation. Newton slopes must be distinguished from residual polynomials
and full local factorizations, as in Gu\`ardia--Montes--Nart \cite{GMN}.

The fixed-first-parameter, variable-product source is already studied as
the \emph{reversed Dickson polynomial}: \cite[Proposition~2.1(ii)--(iii)]{HouMullen}
proves Frobenius and index periodicity for the first kind, and
\cite[Theorem~2.2(3)]{HongQin} gives a second-kind finite-field
periodicity statement. The profile transfer in Section~\ref{sec:frob}
is a short consequence of known periodicity plus M\"obius inversion,
not an independent periodicity theorem. Peng--Chen~\cite{PC}
concern a distinct fixed-second-parameter direction. The
cyclotomic comparison is also separate from the monogenity results of
Karatarakis--Kaur \cite{KK}, which concern factors of unshifted
$(k,t)$-Fibonacci and Lucas polynomials.

The special arithmetic compiler for $A_n=A_{n,1}$ is proved in \cite{P03},
and the critical-value, discriminant and norm calculations are proved in
\cite{P08}. We do not repeat them. The real level geometry proved here is the
input for the rational spectral constructions of the companion moment paper
\cite{P18}.

\section{The source and its parameter derivatives}\label{sec:jets}
The Lucas polynomials are defined over $\Z[P,Q]$ by
\[
 \U_0=0,\quad\U_1=1,\quad\U_{n+1}=P\U_n-Q\U_{n-1},
 \qquad
 \V_0=2,\quad\V_1=P,\quad\V_{n+1}=P\V_n-Q\V_{n-1}.
\]
For roots $\alpha,\beta$ of $z^2-Pz+Q$, the classical formulas are
\begin{equation}\label{eq:binet}
 \U_n(P,Q)=\frac{\alpha^n-\beta^n}{\alpha-\beta},
 \qquad \V_n(P,Q)=\alpha^n+\beta^n.
\end{equation}
At $\alpha=\beta$ the first expression is interpreted by its polynomial
continuation. The identities with Chebyshev and Dickson polynomials are
\[
 D_n(X,a)=\V_n(X,a),\quad 2T_n(X/2)=\V_n(X,1),\quad
 \U_n(X,1)=U_{n-1}(X/2),
\]
where $U_j$ without the calligraphic symbol denotes the second-kind
Chebyshev polynomial. The Dickson convention is described in
\cite{HouMullen}; for the Chebyshev conventions see~\cite[\S18.9]{DLMF}.

Other observations require no new recurrence. For odd $n$,
\[
 (1+x)^n-x^n-1=\V_n(1,-x(x+1))-1,
\]
because the source roots are $1+x,-x$. Likewise $D_n(X,a)-b$ is a level
of the same $\V$-source. These identities are not factorization theorems:
a nonlinear substitution can introduce a new field extension, as
Section~\ref{sec:direction} makes explicit.

For the variable-product specialization put $s^2=-x$. Define the continued
index $\nu$ coefficientwise by
\begin{equation}\label{eq:continued}
 \U_\nu(2,1+x)=\sum_{j\ge0}(-1)^j\binom\nu{2j+1}x^j,
 \qquad
 \V_\nu(2,1+x)=2\sum_{j\ge0}(-1)^j\binom\nu{2j}x^j.
\end{equation}
These series lie in $\Q[\nu][[x]]$: every coefficient is a polynomial in
$\nu$. They are finite polynomials only at nonnegative integer indices.
Every fixed truncation can therefore be differentiated in $\nu$ without a
convergence assertion about a family of infinite degree. Formula
\eqref{eq:binet} is recovered from $(1+s)^\nu,(1-s)^\nu$ as formal binomial
series; the division by $s$ in the odd part is removable.

Set
\begin{equation}\label{eq:logs}
 L(x)=\log(1+x),\qquad
 G_0(x)=\frac{\operatorname{artanh}s}{s}
       =\sum_{j\ge0}\frac{(-x)^j}{2j+1}.
\end{equation}
The even and odd parts of the logarithm are
$\log(1+s)+\log(1-s)=L$ and
$\log(1+s)-\log(1-s)=2sG_0$.

\begin{proposition}[The two index derivatives]\label{prop:twologs}
For every integer $k\ge0$, coefficientwise in $\Q[[x]]$,
\begin{align}
 \left.\partial_\nu\U_\nu\right|_{\nu=k}
   &=\tfrac12\U_kL+\tfrac12\V_kG_0,\label{eq:dU}\\
 \left.\partial_\nu\V_\nu\right|_{\nu=k}
   &=\tfrac12\V_kL-2x\U_kG_0.\label{eq:dV}
\end{align}
All Lucas terms in these formulas have arguments $(2,1+x)$.
\end{proposition}
\begin{proof}
Differentiate the formal binomial powers in \eqref{eq:binet}.
Decomposing each logarithm into its even part $L/2$ and odd part $sG_0$
gives \eqref{eq:dU} and \eqref{eq:dV}; the odd contribution to the latter is
$2s^2\U_kG_0=-2x\U_kG_0$. This is a coefficientwise identity, so no
interchange of infinite analytic limits is used.
\end{proof}

In particular, the derivatives of the vanishing normalized families at
indices $0,1$ are
\begin{equation}\label{eq:tangentmodels}
 \left.\partial_\nu(\U_\nu-1)\right|_1=G_0+\tfrac12L,
 \qquad
 \left.\partial_\nu W_\nu\right|_0=L/x,
 \qquad
 \left.\partial_\nu W_\nu\right|_1=L/x-2G_0.
\end{equation}
Here $W_\nu=(\V_\nu-2)/x$ is a formal series, while
$\U_1-1=W_0=W_1=0$. The coefficients of the two $W$ models are exactly
\begin{equation}\label{eq:modelcoeff}
 [x^i](L/x)=\frac{(-1)^i}{i+1},\qquad
 [x^i](L/x-2G_0)=\frac{(-1)^{i+1}}{(i+1)(2i+1)}.
\end{equation}
Their different denominator patterns explain the different initial drop
positions. Whether the last predicted drop belongs to a finite polynomial
is a separate question.

\subsection{What a first parameter term actually preserves}
Let $v$ be an additive discrete valuation, with $v(0)=+\infty$. The Newton
polygon is the lower convex hull of coefficient points $(i,v(a_i))$.
A line supporting one of its sides must lie below \emph{all} coefficient
points, not just below the proposed vertices.

\begin{lemma}[A supporting-line form of the first-jet principle]\label{lem:jet}
Let $F_\lambda$ be a polynomial family of fixed bounded degree over a
complete discretely valued field, with analytic coefficients near
$\lambda_0$, and $F_{\lambda_0}=0$. Then
\[
 F_{\lambda_0+\delta}/\delta=G+\delta H_\delta,
 \qquad G=\left.\partial_\lambda F_\lambda\right|_{\lambda_0},
\]
where the coefficients of $H_\delta$ are locally bounded.
If $y=\ell(i)$ supports a side of $\NP(G)$ and
\[
 v\bigl(\delta[x^i]H_\delta\bigr)>\ell(i)
\]
for every coefficient index, that side persists in
$\NP(F_{\lambda_0+\delta}/\delta)$ with the same endpoints.
\end{lemma}
\begin{proof}
Taylor expansion gives the displayed identity. At an endpoint of the side,
the error has larger valuation than the coefficient of $G$, so the endpoint
valuation is unchanged. At every other index both summands lie on or above
the supporting line, and the error lies strictly above it. Thus the same
line still supports the polynomial and has the same extreme contact indices.
\end{proof}

The lemma also applies to any fixed truncation of
\eqref{eq:continued}. It gives no automatic information about the omitted
tail. In the next section the tail is controlled by exact binomial
identities and reduction modulo $p$. Lower-hull agreement alone does not
assert agreement of residual polynomials or a complete factorization;
see \cite[\S1.4]{GMN}.

\begin{proposition}[A stable logarithmic lower hull]\label{prop:loghull}
Let $p$ be odd, $a,b\in\Z_p[[x]]$, and $a(0)\in\Z_p^\times$.
Then the formal series $aG_0+bL$ has lower Newton vertices
\begin{equation}\label{eq:logvertices}
 \left(\frac{p^j-1}{2},-j\right),\qquad j=0,1,2,\ldots.
\end{equation}
\end{proposition}
\begin{proof}
Write $I_j=(p^j-1)/2$. At index $I_j$ the contribution of $a(0)G_0$
has valuation $-j$. Every other $G_0$ denominator is strictly below $p^j$,
and every $L$ denominator is at most $I_j<p^j$; their contributions have
valuation at least $1-j$. Thus the vertex value is exact. At an index
$I_j\le i<I_{j+1}$ every denominator in either convolution has valuation
at most $j$, so every contribution has valuation at least $-j$. This lies
on or above the line joining the two asserted vertices. The slopes increase
strictly, proving the full lower hull. Only finitely many convolution terms
enter each coefficient, also when $a,b$ are formal series.
\end{proof}

For orientation, whenever a nonvanishing analytic function $\varphi$ has a
chosen logarithm, the derivative at $\nu=1$ of
$\varphi(t)^{\nu-1}\varphi'(t)-\varphi'(\nu t)$ is
\[
 G^{\varphi}(t)=\varphi'(t)\log\varphi(t)-t\varphi''(t).
\]
For $\varphi=\cos$ on $|t|<\pi/2$ this is
$\sin t\, (G_0(\tan^2t)+L(\tan^2t)/2)$.
For $\varphi=\operatorname{sech}$, putting $x=-\tanh^2t$ gives
\[
 G^{\varphi}(t)=\operatorname{sech}t\tanh t
 \bigl((1+2x)G_0(x)-L(x)/2\bigr).
\]
These identities explain another occurrence of the same lower hull. They do
not transfer the global extremum or an irreducibility theorem to that family.

\section{The finite zero-companion and its last Newton side}\label{sec:W}
Taking $n$ an integer in the even-binomial identity
\eqref{eq:continued}, subtracting $2$ and dividing by $x$ gives:
\begin{equation}\label{eq:Wcoeff}
 W_n(x)=2\sum_{i=0}^{D_n}(-1)^{i+1}\binom n{2i+2}x^i,
 \qquad D_n=\lfloor n/2\rfloor-1.
\end{equation}
The real companion geometry is proved in~\cite{P08}; here we determine the odd-prime
negative-slope polygon. We normalize $v_p(p)=1$.

\begin{lemma}[Binomial error and its coefficient range]\label{lem:binomial}
Let $n\ge2$ be an integer and $p$ an odd prime.
If $a=v_p(n)>0$ and $1\le j\le n$, then
\[
 \binom nj=(-1)^{j-1}\frac nj(1+\varepsilon_j),
 \qquad
 v_p(\varepsilon_j)\ge a-\lfloor\log_p(j-1)\rfloor\quad(j\ge2),
\]
with $\varepsilon_1=0$.
If $a=v_p(n-1)>0$ and $2\le j\le n$, then
\[
 \binom nj=(-1)^j\frac{n-1}{j(j-1)}(1+\varepsilon_j),
 \qquad
 v_p(\varepsilon_j)\ge a-\lfloor\log_p(j-2)\rfloor\quad(j\ge3),
\]
with $v_p(\varepsilon_2)=a$. For $j>n$ both assertions extend with
$\varepsilon_j=-1$, since the displayed bounds are then nonpositive.
In particular the relative error has positive valuation in the respective
ranges $j-1<p^a$ and $j-2<p^a$.
\end{lemma}
\begin{proof}
The exact relative factors are
\[
 1+\varepsilon_j=\prod_{u=1}^{j-1}(1-n/u),
 \qquad
 1+\varepsilon_j=n\prod_{u=1}^{j-2}(1-(n-1)/u),
\]
respectively. When the asserted lower bound is positive, every perturbation
factor is $1$ modulo that power of $p$, which proves the bound. When it is
nonpositive, use integrality instead of multiplying estimates of negative
valuation: the relative factors are the signed integers
$\binom{n-1}{j-1}$ and $n\binom{n-2}{j-2}$. Thus
$v_p(\varepsilon_j)\ge0$ suffices. The cases $j=1,2$ are direct.
\end{proof}

For example \eqref{eq:Wcoeff} and Lemma~\ref{lem:binomial} give
\[
 [x^i]W_n=n\frac{(-1)^i}{i+1}(1+\varepsilon_i)
 \quad(2i+1<p^a,\,p^a\mid n),
\]
and
\[
 [x^i]W_n=(n-1)\frac{(-1)^{i+1}}{(i+1)(2i+1)}(1+\varepsilon_i)
 \quad(2i<p^a,\,p^a\mid n-1),
\]
with relative error of positive valuation. These are finite coefficient statements illustrating the range of the
parameter-jet approximation, not steps in the following proof. The
next theorem determines the endpoint directly from exact coefficients.

\begin{theorem}[All negative Newton sides of $W_n$]\label{thm:W}
Let $n\ge3$ and let $p$ be odd. By the negative-slope part we mean all sides
of $\NP_p(W_n)$ with strictly negative slope, together with their vertices;
when there is no such side, a displayed singleton records only the initial point.
\begin{enumerate}
\item If $p\nmid n(n-1)$, there is no such side.
\item If $a=v_p(n-1)>0$, its vertices are exactly
\begin{equation}\label{eq:Wone}
 \left(\frac{p^j-1}{2},a-j\right),\qquad j=0,\ldots,a.
\end{equation}
\item If $a=v_p(n)>0$, write $n=p^ak$. The initial vertices are
\begin{equation}\label{eq:Wzero}
 (p^j-1,a-j),\qquad j=0,\ldots,a-1.
\end{equation}
If $k=1$, this is the entire negative-slope part (there is no negative side
when also $a=1$). If $k>1$, append one more vertex
\begin{equation}\label{eq:lastvertex}
 \left(p^a\frac{p^b+1}{2}-1,0\right),
 \qquad b=v_p(k-1).
\end{equation}
There are no further negative sides. In particular the predicted vertex
$(p^a-1,0)$ is obtained precisely when $k>1$ and $p\nmid k-1$.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $w_i=[x^i]W_n$. Since $w_0=-n(n-1)$ and all coefficients are
integers, the first assertion is immediate.

Suppose $p\mid n-1$. The exact expression
\[
 w_i=(-1)^{i+1}\frac{n(n-1)}{(i+1)(2i+1)}
              \binom{n-2}{2i}
\]
gives $v_p(w_i)\ge a-v_p((i+1)(2i+1))$.
The two denominator factors cannot both be divisible by $p$. For
$I_j=(p^j-1)/2$ and $I_j\le i<I_{j+1}$ their valuations are at most $j$.
At $i=I_j$, $j\le a$, the binomial is a $p$-adic unit. Indeed
$n-2=p^ac-1$, with $c=(n-1)/p^a$, and
\[
 (1+z)^{p^ac-1}\equiv\frac{(1+z^{p^a})^c}{1+z}\pmod p
\]
has coefficient $(-1)^u$ for $u<p^a$, including $u=p^a-1$.
Thus $v_p(w_{I_j})=a-j$. The intermediate points are above the sides
in \eqref{eq:Wone}. At $I_a$ the height is zero and all remaining
coefficients are integral, so no further negative side is possible.

Now suppose $p\mid n$. The identity
\[
 w_i=(-1)^{i+1}\frac{n}{i+1}\binom{n-1}{2i+1}
\]
gives $v_p(w_i)\ge a-v_p(i+1)$ globally. At
$E_j=p^j-1$, $j<a$, the binomial is a unit because
$2p^j-1<p^a$. Hence $v_p(w_{E_j})=a-j$. The denominator bound places
all other points on or above the infinite polygon with these model drops;
in particular each side in \eqref{eq:Wzero} is a supporting side.

If $k=1$, all coefficients have valuation at least one, because
$i+1\le(n-1)/2<p^a$. Since the height one at $E_{a-1}$ is attained,
no further negative side occurs.

If $k>1$, the known Frobenius identity for reversed Dickson polynomials
\cite[Proposition~2.1(ii)]{HouMullen}, after the present normalization,
gives
\begin{equation}\label{eq:Wfrobenius}
 \overline W_n=x^{p^a-1}\overline W_k^{\,p^a}\quad\text{in }\F_p[x].
\end{equation}
When $p\nmid k-1$, $\overline W_k(0)\ne0$. Otherwise the already proved
second part, with index $k$, shows that the first unit coefficient of
$W_k$ occurs at $(p^b-1)/2$, $b=v_p(k-1)$. Consequently the first unit
coefficient of $W_n$ occurs exactly at the abscissa in
\eqref{eq:lastvertex}. All earlier coefficients to the right of
$E_{a-1}$ have height at least one; all later coefficients have height
at least zero. The side from $(E_{a-1},1)$ to this first unit is therefore
supporting. Its length is at least $p^{a-1}(p-1)$, so its slope is strictly
larger than that of any preceding side. This proves the assertion.
\end{proof}

For clarity, $W_9=18x^3-168x^2+252x-72$ has negative part
$(0,2)\!\to\!(2,1)$ at $p=3$, whereas $W_{10}$ has negative vertices
$(0,2),(1,1),(4,0)$. The first-jet series for $W_9$ has another model drop
at index eight, which does not exist in that polynomial. The last side in
\eqref{eq:lastvertex} records exactly the information absent from that
formal prediction.

Each nonempty side in Theorem~\ref{thm:W} has vertical drop one. Therefore
its root group is a single irreducible factor over $\Q_p$ of degree equal
to the horizontal length: the reduced slope has denominator equal to that
length, so every irreducible factor in the group has at least that degree
by the Newton polygon theorem \cite[\S1.4]{GMN}. This conclusion concerns
only positive-valuation roots. It makes no claim about the horizontal or
positive-slope parts, nor about global irreducibility of $W_n$.

\begin{corollary}[A full-side irreducible family]\label{cor:fullside}
For every odd prime $p$ and integer $b\ge0$,
$W_{p(p^b+1)}$ is irreducible over $\Q$.
\end{corollary}
\begin{proof}
Here $n=p(p^b+1)$, $v_p(n)=1$, $k=p^b+1$, and
$v_p(k-1)=b$. Part (3) of Theorem~\ref{thm:W} gives the
single negative side from $(0,1)$ to
$(p(p^b+1)/2-1,0)$, which spans the entire degree of $W_n$.
Its height is one and its horizontal length is the degree, so the
Newton polygon factor-degree theorem forces irreducibility over
$\Q_p$, and hence over $\Q$. Equivalently, this special family is
$p$-Eisenstein: by Lucas's congruence, for
$n=p^{b+1}+p$ the only indices $j$ for which
$\binom nj\not\equiv0\pmod p$ are
$j\in\{0,p,p^{b+1},n\}$. Since $p$ is odd, all intermediate
even-index binomial coefficients in \eqref{eq:Wcoeff} vanish modulo
$p$, while the leading coefficient is $\pm2$ and the constant
coefficient $-n(n-1)$ has valuation one.
\end{proof}

\begin{corollary}[An Eisenstein companion]\label{cor:Eisenstein}
For every odd prime $p$, $W_{p+1}$ is irreducible over $\Q$.
\end{corollary}
\begin{proof}
The polynomial $W_{p+1}/2$ has leading coefficient $\pm1$. Every other
coefficient is divisible by $p$, and its constant coefficient is
$-p(p+1)/2$, of valuation one. Eisenstein applies. This also agrees with
the single side of \eqref{eq:Wone} for $a=1$.
\end{proof}

The complete local geometry of the critical polynomial $A_n$, and its
separate arithmetic applications, are proved in \cite[\S2]{P03}.
Equation~\eqref{eq:tangentmodels} explains the related denominator pattern
without requiring a second proof of those results here.

\section{Level motion and the exact interlacing interval}\label{sec:levels}
We now keep $n$ fixed and vary $q$. This is a different deformation from
varying the index near $0$ or $1$. Its boundary is a real contact, not a
loss of $p$-adic precision.

Put $m=\lfloor(n-1)/2\rfloor$. The binomial formula and the substitution
$x=\tan^2\theta$ give
\begin{equation}\label{eq:Bntrig}
 B_n(x)=\frac{\sin(n\theta)}{\sin\theta\cos^{n-1}\theta},
 \qquad 0<\theta<\pi/2.
\end{equation}
In particular $B_n$ has exactly $m$ simple positive roots
$\tan^2(j\pi/n)$, $1\le j\le m$.

\begin{lemma}[All neighbouring contacts]\label{lem:contacts}
For $n\ge3$, the polynomial $H_n=B_{n+2}-B_n$ has $m+1$ simple positive
roots $\eta_0<\cdots<\eta_m$. If $b_j=B_n(\eta_j)$, then
\begin{equation}\label{eq:contactvalues}
 \sgn b_j=(-1)^j,\qquad
 |b_j|=\frac{2(1+\eta_j)^{n/2}}{\sqrt{\eta_j(\eta_j+4)}}.
\end{equation}
\end{lemma}
\begin{proof}
Directly from \eqref{eq:Bntrig},
\[
 H_n(\tan^2\theta)=\sec^n\theta
          \bigl(2\cos(n\theta)-\tan\theta\sin(n\theta)\bigr).
\]
For each $0\le j\le m$ the equation $\tan(n\theta)=2\cot\theta$ has
exactly one root in
$(j\pi/n,(j+1/2)\pi/n)$, with the final endpoint interpreted as $\pi/2$
when $n$ is odd. The left side is strictly increasing from zero to
infinity and the right side strictly decreases. At a solution their
derivatives have opposite signs, so the corresponding zero of $H_n$ is
simple. Its degree is $m+1$, leaving no additional roots. The sine has
sign $(-1)^j$ and absolute value $2/\sqrt{\eta_j+4}$ at that point;
substitution in \eqref{eq:Bntrig} proves \eqref{eq:contactvalues}.
\end{proof}

Define the natural boundary levels
\begin{equation}\label{eq:qboundary}
 q_-(n)=\max_{j\text{ odd}}b_j<0,
 \qquad q_+(n)=\min_{j\text{ even}}b_j>0,
 \qquad I_n=(q_-(n),q_+(n)).
\end{equation}
Both parity sets are nonempty because $n\ge3$.

\begin{theorem}[The full positive interlacing chamber]\label{thm:chamber}
The polynomials $A_{n,q}$ and $A_{n+2,q}$ have only simple positive roots
and strictly interlace in the order
\[
 r_{n+2,1}<r_{n,1}<r_{n+2,2}<\cdots<r_{n,m}<r_{n+2,m+1}
\]
if and only if $q\in I_n$. At each finite endpoint of $I_n$ the two
polynomials have a common positive root. Thus this is the entire set of
strict positive interlacing levels, not just its component through zero.
\end{theorem}
\begin{proof}
For $q\in I_n$, the values $A_{n,q}(\eta_j)$ have signs $(-1)^j$.
There is therefore one root $r_i$ in each $(\eta_{i-1},\eta_i)$;
degree $m$ proves completeness and simplicity. Also $q<q_+\le b_0<n$:
$\eta_0$ is before the first root of $B_n$, where the product over its
positive roots shows that $B_n$ strictly decreases from $n$.
Hence $A_{n+2,q}(0)>0$.
At $r_i$, the value $A_{n+2,q}(r_i)=H_n(r_i)$ has sign $(-1)^i$.
Together with the leading sign $(-1)^{m+1}$ this places one root of
$A_{n+2,q}$ in every required gap, including both outside gaps. Its degree
again proves completeness and simplicity.

Conversely, suppose the two polynomials strictly interlace as stated.
At the roots $r_i$ of $A_{n,q}$, $H_n(r_i)$ has sign $(-1)^i$.
Since $H_n(0)=2$ and its leading sign is $(-1)^{m+1}$, its $m+1$ roots
interlace with the $r_i$. Consequently $A_{n,q}(\eta_j)$ has sign
$(-1)^j$, which is exactly all inequalities defining $I_n$.
At an endpoint one of these inequalities becomes equality at some
$\eta_j$, producing the asserted common root.
\end{proof}

\begin{corollary}[Root motion and the size of the chamber]\label{cor:motion}
Every ordered root of $A_{n,q}$ is real analytic on $I_n$, with
\[
 \sgn\frac{d r_{n,j}}{dq}=(-1)^j.
\]
Put
\begin{equation}\label{eq:gamma}
 x_n=\frac{-(2n-3)+\sqrt{4n^2-8n+1}}{n-2},\qquad
 \gamma_n=\frac{2(1+x_n)^{n/2}}{\sqrt{x_n(x_n+4)}}.
\end{equation}
Then $(-\gamma_n,\gamma_n)\subseteq I_n$, $\gamma_n>\sqrt n$, and
\begin{equation}\label{eq:chamberasympt}
 q_+(n)\sim -q_-(n)\sim\sqrt{en}\qquad(n\longrightarrow\infty).
\end{equation}
In particular $[-1,1]\subset I_n$, and at $q=0$ the roots are
$\tan^2(j\pi/n)$.
\end{corollary}
\begin{proof}
The implicit function theorem gives $r_j'=1/B_n'(r_j)$. Since the leading
sign is $(-1)^m$, the derivative at its $j$th root has sign $(-1)^j$.
The ordered simple roots consequently give global analytic branches on
$I_n$.

For $f_n(x)=2(1+x)^{n/2}/\sqrt{x(x+4)}$, logarithmic differentiation gives
one positive critical point, solving
\[
 (n-2)x^2+(4n-6)x-4=0.
\]
As $f_n$ tends to infinity at both ends, its minimum is the value
$\gamma_n$ in \eqref{eq:gamma}. Moreover
\[
 4(1+x)^n-nx(x+4)\ge4+n(2n-3)x^2>0,
\]
by the first three binomial terms, proving $\gamma_n>\sqrt n$.
Formula~\eqref{eq:contactvalues} now implies the inclusion.

Finally $x_n\sim1/n$, whence $\gamma_n\sim\sqrt{en}$. This is a lower
bound for each endpoint magnitude. For the matching upper bounds, write
$\eta_j=\tan^2\theta_j$. The contact equation is
\[
 n\theta_j+\arctan(\tan\theta_j/2)=(j+1/2)\pi,
\]
so $(j+1/2)\pi/(n+1)<\theta_j<(j+1/2)\pi/n$.
For each parity choose $j+1/2=\sqrt n/\pi+O(1)$; these indices lie in the
allowed range for all sufficiently large $n$. Then $n\eta_j\to1$ and
$f_n(\eta_j)\sim\sqrt{en}$. The definitions of $q_+,q_-$ give both
upper bounds and complete the proof.
\end{proof}

For $n=3$, $H_3=x^2-9x+2$, and
\[
 I_3=\left(\frac{-3-\sqrt{73}}2,\frac{-3+\sqrt{73}}2\right).
\]
The endpoints are algebraic contact levels, not chosen numerical cutoffs.
Within the safe interval one already has
\[
 A_{5,1/4}(x)=(x-1/2)(x-19/2).
\]
Thus strict positive interlacing and analytic motion of the roots do not
imply irreducibility over $\Q$. The positive spectral representation that
uses this interlacing is a separate result of \cite{P18}.

\section{Changing the observation changes the arithmetic}\label{sec:direction}
The fixed-product direction admits exact factorizations. It provides a useful
comparison with the variable-product level family, without a claim about
unsolved specializations of the latter.

\begin{proposition}[The cyclotomic direction]\label{prop:orthogonal}
For $m\ge1$, writing $U_j^*=\U_j(X,1)$, one has
\begin{align}
 U_{2m+1}^*-1&=\V_{m+1}(X,1)U_m^*,\label{eq:oddorth}\\
 U_{2m}^*-1&=(U_{m+1}^*-U_m^*)(U_m^*+U_{m-1}^*).\label{eq:evenorth}
\end{align}
Every root of $U_n^*-1$, $n\ge2$, is a real cyclotomic number.
The splitting field is abelian over $\Q$, and the polynomial is reducible
for all $n\ge4$. Multiplicities are those in the displayed factorizations.
\end{proposition}
\begin{proof}
Apply the sine addition identities to
$U_j^*=(\sin j\theta)/\sin\theta$, $X=2\cos\theta$.
They give \eqref{eq:oddorth} and \eqref{eq:evenorth} on an infinite set,
hence as polynomial identities. For $n\ge4$ both factors are nonconstant;
for $n=3$ the polynomial is instead $X^2-2$.

For any root $X$, choose $z\ne0$ with $X=z+z^{-1}$.
The values $X=\pm2$ are not roots because $U_n^*(2)=n$ and
$U_n^*(-2)=(-1)^{n-1}n$. Thus the Laurent form of \eqref{eq:binet} gives
\[
 (z^{n-1}-1)(z^{n+1}+1)=0.
\]
Every such $z$ is a root of unity, so $X=z+z^{-1}$ is real and lies in a
cyclotomic field. A compositum of these fields is abelian; its subfield
containing all roots is therefore an abelian splitting field.
\end{proof}

For the odd-index identity, the cyclotomic description also determines
all root multiplicities: the roots are simple except when
$n\equiv1\pmod4$, in which case $X=0$ is a double root.
This is consistent with the displayed product and the intersections
of the two cyclotomic root families.

This is a statement about a specified level and direction, not about every
Lucas polynomial. In particular, belonging to a cyclotomic field by itself
would not imply reducibility; the nontrivial factorizations above establish
that separate conclusion.

\begin{proposition}[A quadratic change of observation]\label{prop:pullback}
Let $f\in\Q[Y]$ be irreducible of degree $m\ge1$, with root $\alpha$,
and suppose $f(-1/4)\ne0$. Then
\[
 f(X(X+1))\text{ is irreducible over }\Q
 \quad\Longleftrightarrow\quad
 1+4\alpha\text{ is not a square in }\Q(\alpha).
\]
A nonsquare rational norm of $1+4\alpha$ is sufficient, but not necessary,
for the right-hand condition.
\end{proposition}
\begin{proof}
If $y(y+1)=\alpha$, then $\Q(\alpha)\subseteq\Q(y)$ and
$[\Q(y):\Q]=m[\Q(y):\Q(\alpha)]$. The second degree is two exactly
when the discriminant $1+4\alpha$ is nonsquare. Equality to $2m$ is exactly
irreducibility of the composition. This is the quadratic case of the
classical composition criterion, recorded for example in
\cite[Lemma~3.9]{FS}. The norm of a square is a square, proving the sufficient
condition. The converse does not hold. For
$f(Y)=Y^2+2Y+1/2$ and $\alpha=-1+\sqrt2/2$, the element
$1+4\alpha=-3+2\sqrt2$ is negative in both real embeddings and hence
is not a square in $\Q(\sqrt2)$, whereas its rational norm is one.
\end{proof}

\begin{proposition}[A ladder observation]\label{prop:ladder}
Let $3\le m<d$ with $d\equiv m\pmod2$, and put
\[
 L_{d,m}(x)=m(1+x)^{(d-m)/2}B_m(x)-d.
\]
For $\pi/2<s<\pi$, the stationary points of
$\cos^d(s/m)-\cos s$ correspond exactly to its roots with
$x=\tan^2(s/m)$ in the corresponding open positive interval. Moreover,
with $P_m=\U_m(2,-1)>0$,
\[
 L_{d,m}(0)=m^2-d,\qquad
 L_{d,m}(-2)=(-1)^{(d-m)/2}mP_m-d.
\]
Thus $0$ is a polynomial root exactly when $d=m^2$, and $-2$ exactly
when $d=mP_m$ and $(d-m)/2$ is even. Neither value lies in the stationary
interval under consideration. The identity defining $L_{d,m}$ also makes sense in the boundary case
$m=d$ (outside the stated stationary-range hypothesis) and then
specializes to $L_{d,d}=dA_{d,1}$.
\end{proposition}
\begin{proof}
Writing $\theta=s/m\in(0,\pi/2)$, differentiation yields
$m\sin(m\theta)=d\cos^{d-1}\theta\sin\theta$.
Divide by the nonzero $\sin\theta\cos^{m-1}\theta$ and use
\eqref{eq:Bntrig}. This is precisely $L_{d,m}(\tan^2\theta)=0$,
with no extra roots admitted outside the stated interval.
The evaluations follow from $B_m(0)=m$ and $B_m(-2)=\U_m(2,-1)$.
The latter is positive by its recurrence $P_{m+1}=2P_m+P_{m-1}$,
$P_1=1,P_2=2$, which proves the root conditions.
\end{proof}

\section{Frobenius transfers a finite factor profile}\label{sec:frob}
A final example records a consequence of established reversed-Dickson
periodicity for infinitely many indices, without a new claim of priority
for the underlying functional identity. We count \emph{distinct} irreducible factors; repeated factors
and the exceptional point $x=0$ must not be inferred from these counts.

\begin{theorem}[Reversed-Dickson periodicity: a factor-count corollary]\label{thm:profile}
Let $p$ be odd, $e\ge1$, $2e\mid a$, and let $h,k\ge0$ with $h+k\ge2$.
For every $x\in\F_{p^e}^{\times}$, in accordance with the
known second-kind reversed-Dickson periodicity
\cite[Theorem~2.2(3), preprint arXiv:1404.2127]{HongQin},
\begin{equation}\label{eq:functionidentity}
 A_{hp^a+k,1}(x)=A_{h+k,1}(x).
\end{equation}
Consequently, let $R\ge1$ and suppose
$2\operatorname{lcm}(1,\ldots,R)\mid a$. The numbers of distinct monic irreducible factors of
each degree $1\le j\le R$, excluding $x$, are equal for these two
reductions. The factor $x$ itself is present exactly when the index is
$1$ modulo $p$ and is to be checked separately for each polynomial.
\end{theorem}
\begin{proof}
The two roots $\alpha,\beta$ of $z^2-2z+(1+x)$ belong to
$\F_{p^{2e}}$. They are distinct for $x\ne0$, since their discriminant
is $-4x$. Thus $\alpha^{p^a}=\alpha$, $\beta^{p^a}=\beta$, and
\eqref{eq:binet} proves \eqref{eq:functionidentity}. A zero source root
at $x=-1$ causes no difficulty: both indices are positive, so its positive
powers vanish.

For a nonzero $f\in\F_p[x]$, let $N_e(f)$ count its distinct nonzero roots
in $\F_{p^e}$ and let $I_j(f)$ count its distinct degree-$j$ irreducible
factors other than $x$. Finite fields are perfect, so
\[
 N_e(f)=\sum_{j\mid e}jI_j(f),\qquad
 I_j(f)=\frac1j\sum_{e\mid j}\mu(j/e)N_e(f).
\]
The hypothesis gives equality of all required $N_e$, hence of the
$I_j$. Finally $A_{n,1}(0)=n-1$ gives the exceptional root assertion.
\end{proof}

For example, with $p=5$, $h=1$, $k=2$ and the stated divisibility of $a$,
the seed $A_{3,1}=2-x$ shows that $A_{5^a+2,1}$ has exactly one distinct
nonzero linear factor and no distinct nonzero factors of degrees
$2,\ldots,R$. This is a statement about its reductions, not about rational
irreducibility. Equality in \eqref{eq:functionidentity} is equality of
functions on the specified fields, not equality in $\F_p[x]$.

Odd characteristic is essential for this proof. At $p=2$,
$\U_{2j}(0,1+x)=0$ and $\U_{2j+1}(0,1+x)=(1+x)^j$; that is a different
observation law. Even the $\V$ identity at a double source root does not
justify division by $\alpha-\beta$ for $\U$.

\section{Eisenstein completeness and stable interlacing}\label{sec:strength-W}
The negative Newton polygon describes a large family of locally
irreducible companions.  For the particularly simple Eisenstein
criterion one can say exactly when it works, without an exhaustive
search.  The same paper's real contact mechanism gives a different,
parameter-uniform strengthening: a fixed level remains inside every
successive two-step interlacing chamber.

\begin{theorem}[All odd-prime Eisenstein companions]
\label{thm:strength-eisenstein}
For $n\ge4$ and an odd prime $p$, the polynomial $W_n$ (equivalently
$W_n/2$) is $p$-Eisenstein if and only if
\[
 n=p+1\quad\hbox{or}\quad n=p(p^b+1)
 \quad\text{for some integer }b\ge0.
\]
\end{theorem}
\begin{proof}
The constant coefficient is $-n(n-1)$, so a necessary condition
is that $p$ divide exactly one of $n,n-1$ to the first power.
The leading coefficient of~\eqref{eq:Wcoeff} is $\pm2$ for even
$n$ and $\pm2n$ for odd $n$. Hence when $p\mid n$ it is a
$p$-unit only for even $n$, whereas when $p\mid n-1$ it is
always a $p$-unit.

Suppose $n=1+pc$ with $p\nmid c$. If $c\ge2$, the even index
$p+1$ satisfies
$4\le p+1\le2\lfloor n/2\rfloor-2$, so it is an
intermediate coefficient index. Lucas's theorem gives
$\binom n{p+1}\equiv c\not\equiv0\pmod p$.
Therefore $c=1$ and $n=p+1$; no parity assumption on $c$
or $n$ is needed.

If $n=pk$ with $p\nmid k$, then $k$ must be even.
Lucas's theorem gives
$\binom{pk}{pt}\equiv\binom kt\pmod p$,
so every proper even $t$ in $(0,k)$ must satisfy
$\binom kt\equiv0\pmod p$.
Write $k$ in base $p$.  Its units digit is nonzero.
If it is at least two and $k>2$, the allowable choice $t=2$
contradicts the condition.  Any higher digit at least two similarly
allows a proper even $t=2p^j$. Hence, apart from $k=2$, every
nonzero digit is one, with units digit one. If two higher positions
were nonzero, choosing $t=p^i+p^j$ gives another prohibited even
index. Since $p$ is odd, the parity of $k$ equals that of the sum of
its base-$p$ digits. A units digit $1$ and an even $k$ therefore
force at least one further nonzero digit. Thus $k=1+p^b$ for
some $b\ge1$; the case $k=2$ is $b=0$.
Conversely, Lucas's theorem shows that for $k=1+p^b$ the only
indices with $\binom{pk}{j}\not\equiv0\pmod p$ are
$j=0,p,p^{b+1},pk$; among the even indices only the last is
positive.  The constant valuation is one and the leading
coefficient is a unit. The family $n=p+1$ is the other Eisenstein case, already proved
in Corollary~\ref{cor:Eisenstein}; the full-side family agrees
with Corollary~\ref{cor:fullside}.
\end{proof}

\begin{corollary}[Chains of strictly interlacing levels]
\label{cor:strength-chains}
For every $n\ge3$ and each fixed $|q|<\gamma_n$, all adjacent
pairs in
\[
 A_{n,q},\ A_{n+2,q},\ A_{n+4,q},\ldots
\]
strictly interlace with positive simple roots. In particular this
holds for $|q|\le\sqrt n$.
\end{corollary}
\begin{proof}
For $x>0$ the comparison function from~\eqref{eq:gamma} is
$f_n(x)=2(1+x)^{n/2}/\sqrt{x(x+4)}$ and satisfies
$f_{n+2}(x)=(1+x)f_n(x)>f_n(x)$.
Each minimum is achieved in the interior of $(0,\infty)$;
evaluating at the minimizer of $f_{n+2}$ gives
$\gamma_{n+2}>\gamma_n$.  Iterating and applying
Corollary~\ref{cor:motion} yields the chain.
That corollary also proves $\gamma_n>\sqrt n$.
\end{proof}

The inclusion $I_n\subseteq I_{n+2}$ does \emph{not} follow and is
false in general. For instance, $q=-6$ belongs to $I_4$ but not
$I_6$, by the explicit contact endpoints from
Lemma~\ref{lem:contacts}. It is the nested \emph{interior lower bound}
$(-\gamma_n,\gamma_n)$ that is increasing.

\section{Scope and further questions}\label{sec:scope}
The results distinguish three kinds of information. A first parameter term
predicts initial valuation drops, but the finite last side requires the
additional index information in \eqref{eq:lastvertex}. Real interlacing is
exactly controlled by contact levels, but leaves rational reducibility
undetermined. Frobenius transfers distinct short-factor counts, but does not
preserve all multiplicities or provide a global factorization theorem.

The remaining questions are therefore specific. One may seek the horizontal
and positive-slope factorization of $W_n$, the residual structures beyond
the height-one sides, or higher parameter terms when a first term is not
sufficient. Another problem is to classify arithmetic levels inside $I_n$;
that needs information not supplied by the real chamber itself. More
complicated observations may require several coordinates to recover their
source, but the general theory of such recovery is not part of the present
paper.

All constants and cutoffs used here arise from coefficient denominators,
prime-power valuations, supporting lines or exact contact values. No finite
scan is a premise of a theorem. The results for the critical-value norm in
\cite{P08} and for global factor exclusion in \cite{P03} retain their own
hypotheses; a common source is not a substitute for those proofs.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}